\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode
 \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,breaklinks=true]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={Sharp state complexity for a quadratic Bernoulli factory},pdfauthor={Robert Barritz},pdfsubject={Exact deterministic finite-state Bernoulli factories},pdfkeywords={Bernoulli factory, finite automaton, state complexity, positive polynomial, runs}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ellw}{\ell_{\mathrm{w}}}
\newcommand{\ellf}{\ell_{\mathrm{f}}}
\newcommand{\ellwalk}{\ell_{\mathrm{walk}}}
\newcommand{\suppfile}{\nolinkurl{Bernoulli_memory_support_v2.zip}}
\PaperTitle{Sharp state complexity for a quadratic Bernoulli factory}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{2}
\PaperEditionDate{28 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
A deterministic finite-state Bernoulli factory reads an unknown $p$-coin,
with every transient state charged, including randomness extraction. For
$f_m(p)=1/[2(1+2^m(2p-1)^2)]$, $m\ge1$ integral, we give two exact
realizations with $O(2^{m/2})$ states, matching the classical lower order.
The first realizes positive coefficient profiles through four bounded-run
word languages and has a smaller explicit state constant. The second samples
the same profiles through medians of subsets of sizes one, three and five,
then tests geometric monomials using adjacent coupled random walks.
It uses at most $12000d$ states, where $d=\lceil\sqrt{3(2^{m+1}+1)}\rceil$,
and has expected toss count at most $600d^4$ uniformly for
$p\in[1/4,3/4]$, and at most $200(d+1)d^2$ at $p=1/2$.
Thus optimal state order is compatible with polynomial mean time in $2^m$.
This replaces the first realization's $\exp(\Theta(2^{m/2}))$ fair-bias
toss cost without using a free coin, arithmetic register or continuation.
\end{abstract}
\PaperAssuranceStatus{The results are candidate theorems under AIM-R
v2.6 Accepted~\cite{aimr}; its established-status threshold has not been met.
The support consists of the general arguments below, exact finite graph
certificates and documented AI review. The universal constructions are not
formally verified, and no human mathematical proof examination is documented.}

\section{Model and main result}
A machine has a designated start, finitely many transient states and two
absorbing states labelled $0$ and $1$. Each transient state consumes exactly
one independent toss of an unknown coin and follows its deterministic heads
or tails edge. We count all transient states, including the start, counters,
control and randomness-extraction states. The absorbing states are not counted.
The machine must terminate almost surely for each $p\in(0,1)$; no condition is
imposed at $p=0,1$, and expected toss bounds below refer to these original input tosses.

For a function $f:(0,1)\to(0,1)$, write $s(f)$ for the minimum count in this
model. Mossel and Peres~\cite{mp} characterize the functions obtainable by
finite automata and pose the minimum-size problem in their Problem~4.1.
Their Proposition~2.3 already bounds rational degree by automaton size.
Their block simulation (Proposition~2.5 and Lemma~2.7) realizes nonnegative
Bernstein representations by word sets and restart. Here the forest expansion
makes positivity and homogeneity explicit, and the selected word languages
implement our positive profiles with linearly many charged states.
We study the particular family
\begin{equation}\label{eq:target}
 E=2^m,\qquad f_m(p)=\frac{1}{2[1+E(2p-1)^2]},
 \qquad m\in\Z_{\ge1}.
\end{equation}
A separate machine is compiled for each fixed $m$, without knowing $p$.
The quantifiers are $\forall m\in\Z_{\ge1}\ \exists M_m\
\forall p\in(0,1)$. In particular, no parameter register is provided online.

\begin{samepage}
\begin{theorem}\label{thm:main}
For every positive integer $m$, put
\[
 d=\left\lceil\sqrt{3(2^{m+1}+1)}\right\rceil,\qquad
 \phi_m=2\arctan\!\left(\frac{1}{\sqrt{2^{m+1}}}\right).
\]
Then
\begin{equation}\label{eq:bounds}
 \left\lceil\frac{\pi}{\phi_m}\right\rceil
 \le s(f_m)\le 28d+24(3m+9).
\end{equation}
Consequently $s(f_m)=\Theta(2^{m/2})$ as $m\to\infty$.
\end{theorem}
\end{samepage}
Theorem~\ref{thm:main} is proved in Sections~\ref{sec:lower}--\ref{sec:construction}.

\begin{theorem}\label{thm:fast}
For every positive integer $m$ and $d$ as in Theorem~\ref{thm:main}, there
is an exact realization of $f_m$ with at most $12000d$ transient states,
almost-sure termination for every $0<p<1$, and
\[
 \sup_{p\in[1/4,3/4]}\E_p T\le600d^4,
 \qquad \E_{1/2}T\le200(d+1)d^2.
\]
Its state count is $O(2^{m/2})$, its central mean cost is $O(2^{2m})$,
and its fair-bias mean cost is $O(2^{3m/2})$.
\end{theorem}

Theorem~\ref{thm:fast} is proved in Section~\ref{subsec:fastproof}.

Theorem~\ref{thm:main} retains the smaller state constant, while
Theorem~\ref{thm:fast} addresses the time cost of that realization.
Version~1 contained the first construction and its time limitation; the
second construction is the addition in this version. The two machines
give a choice of resources rather than a claim of a best leading constant.

The lower scale is classical: it follows from a positive-polynomial sector
obstruction of the type in Motzkin and Straus~\cite[Theorem~2.1]{ms}.
The contribution here is the explicit upper realization. A low-degree
positive coefficient representation alone does not account for the states
needed to implement its coefficients. We instead express the entire
representation through a fixed number of simple word events and select one
event before reading its word. The elementary implementation that stores
both the position and head count over a length-$d$ block has
$\sum_{i=0}^{d-1}(i+1)=d(d+1)/2=\Theta(d^2)=\Theta(2^m)$ counting states,
before its terminal selections. Our languages need only a bounded run count
per position, giving $O(d)$ states for all tests.

The choose/test/restart principle is a standard Bernoulli race
\cite[Theorem~2.5 and Corollary~2.6]{race}. Our task is to implement that principle
with every state charged. Removing a logarithmic randomness overhead has
precedent for finite-memory bias estimation~\cite{berg}; that long-run risk
objective is different from the exact halting response~\eqref{eq:target}.
We make no claim of novelty for mixtures, fair extraction, positive
multipliers or the lower bound. The specific positive decomposition and its
charged realization are the proposed contribution. Positive multipliers for
quadratics with degree on the inverse-root-angle scale are classical:
Meissner~\cite{meissner} obtained the optimal degree, with a modern proof
in Riggs~\cite{riggs}. The additional requirement here is a multiplier whose
two product coefficient arrays admit the fixed four-language decomposition.

Morina et al.~\cite[Section~5]{morina} propose positive ladders and perfect
sampling, allow alternatives to their displayed CFTP algorithm, and conjecture
a finite automaton on $\{0,\ldots,k\}^2$, with $(k+1)^2$ states.
For a ladder degree $k=\Theta(d)$ this count is $\Theta(E)$, rather than
the linear-in-$d$ bound here. We do not
resolve it in general. Wilson's read-once CFTP~\cite{wilson} already avoids
history replay. Its retained sets and state need not have only linearly many
configurations. Our distinction is quantitative: explicit fully charged H/T
graphs with the stated joint state and time bounds, not novelty of coupling,
hypergeometric sampling, fair extraction or restart normalization.

\section{The classical lower scale}\label{sec:lower}
We give the lower argument to specify its connection to the state model.
For homogeneous polynomials, coefficients below refer to the basis
$p^kq^{n-k}$, without binomial normalization.

\begin{lemma}[Absorption forests]\label{lem:forest}
Suppose a machine has $n$ transient states after deleting those unreachable
from its start, halts almost surely at every interior bias, and has both
outputs reachable. Its success probability is $A(p,q)/D(p,q)$ at $q=1-p$,
where $D:=A+F$ and $A,F$ are nonzero homogeneous degree-$n$ polynomials with
nonnegative integer coefficients.
\end{lemma}
\begin{proof}
Choose one labelled outgoing edge at every transient vertex and retain the
choices having no transient directed cycle. Each retained choice is a forest
rooted at the two outputs. Let $A$ sum its product edge weights when the start
path ends at $1$, and $F$ when it ends at $0$.

Here is the standard tree-theorem justification of the ratio. Reset both
outputs deterministically to the start. The resulting finite chain is
irreducible: every retained vertex is reachable from the start and has a
path to an output. The Markov chain tree theorem~\cite{tree} expresses
stationary masses by sums of rooted tree weights. A tree rooted at output
$c$ loses the other output's reset edge to give exactly a forest whose start
path reaches $c$; adding that edge reverses the operation. Thus those two
tree sums are $F$ and $A$. A regenerative cycle from the start visits exactly
one output, so the output-$1$ probability is the stationary mass at $1$
divided by the total stationary mass at the outputs, namely $A/(A+F)$.
At a fixed interior bias, finite-state almost-sure absorption gives finite
mean cycle length, justifying this ratio.

Every forest chooses $n$ labelled input edges, so its weight is $p^kq^{n-k}$.
This proves homogeneity and nonnegative integer coefficients. Parallel H/T
edges remain separate labels, even if their destinations coincide.
\end{proof}

\begin{proposition}\label{prop:lower}
Every realization of $f_m$ has at least $\lceil\pi/\phi_m\rceil$ transient states.
\end{proposition}
\begin{proof}
Delete unreachable states; this preserves the output function and cannot
increase the count. Both outputs are reachable since $0<f_m(p)<1$.
Set $z=p/q$ and dehomogenize Lemma~\ref{lem:forest}. Write
\[
 S=(1+z)^2,\qquad
 Q=(E+1)z^2-2(E-1)z+(E+1).
\]
The target is $S/(2Q)$, with $\gcd(S,Q)=1$ because $Q(-1)=4E\ne0$.
Hence $A=SR_0$ and
\[
 F=(2Q-S)R_0,\qquad
 Q_0:=2Q-S=(2E+1)z^2-2(2E-1)z+(2E+1)
\]
for a polynomial $R_0$ over $\mathbb Q$. The quadratic $Q_0$ has negative
discriminant and root product $1$, so its roots are $e^{\pm i\theta}$ with
\[
 \cos\theta=\frac{2E-1}{2E+1}
 =\cos\!\left(2\arctan\frac{1}{\sqrt{2E}}\right)=\cos\phi_m,
 \qquad 0<\theta,\phi_m<\pi.
\]
Thus the nonzero polynomial $F$ has nonnegative coefficients, degree at most
$n$, and vanishes at $e^{i\phi_m}$, a root of $Q_0$. If a polynomial of degree $t$ with nonnegative
coefficients vanished there with $t\phi_m<\pi$, rotating the vectors
$1,e^{i\phi_m},\ldots,e^{it\phi_m}$ would place them in one strict open
half-plane, an impossibility for a nonzero nonnegative combination.
Thus $n\phi_m\ge\pi$. Also
$\pi/\phi_m=(\pi/\sqrt2+o(1))\sqrt E$.
\end{proof}

\section{A positive representation by four word languages}\label{sec:languages}
Put
\[
 b=2E+1,\quad a=b-2,\quad d=\lceil\sqrt{3b}\rceil,\quad
 u_k=k(d-k),\quad r_k=u_k(d^2+u_k)\quad(0\le k\le d).
\]
Define
\begin{equation}\label{eq:certificate}
 R(z)=\sum_{k=1}^{d-1}r_kz^{k-1},\qquad
 \alpha=(1+z)^2R,\qquad \beta=(b-2az+bz^2)R.
\end{equation}
Write $\alpha_k=[z^k]\alpha$ and $\beta_k=[z^k]\beta$ for $0\le k\le d$.
Both products have degree $d$, and
\begin{equation}\label{eq:ratio}
 \frac{\alpha(z)}{\alpha(z)+\beta(z)}
 =\frac{(1+z)^2}{2[(E+1)z^2-2(E-1)z+(E+1)]}.
\end{equation}
Their degree-$d$ homogenizations therefore have ratio $f_m(p)$ at $q=1-p$.

A \emph{run} is a maximal nonempty consecutive string of identical letters.
Let $\mathcal M=\{H^d,T^d\}$. For $j=1,2,3$, let $\mathcal L_{2j}$ consist of
the words of length $d$ of the form $(H^+T^+)^j$, where each run is nonempty.
Thus the first letter is H and the last is T; we do not include the opposite
orientation. Write $P_{\mathcal M},P_2,P_4,P_6$ for their probability
polynomials in $p,q$.

At an interior head count $1\le k\le d-1$, the four word counts are
\begin{equation}\label{eq:basis}
 0,\quad 1,\quad v_k=(k-1)(d-k-1),\quad
 w_k=\binom{k-1}{2}\binom{d-k-1}{2}.
\end{equation}
Indeed, $j$ H runs and $j$ T runs are specified by positive compositions of
$k$ and $d-k$, giving
$\binom{k-1}{j-1}\binom{d-k-1}{j-1}$ words.
At $k=0,d$ the counts are $1,0,0,0$. The formula also handles $d<6$:
the six-run language is then empty.

The choice of multiplier is guided by these counts. Its symmetric quartic
coefficients $r_k$ make every interior product coefficient a quadratic in
$u_k=k(d-k)$. The three interior language counts $1,v_k,w_k$ span exactly
those quadratics, since $u_k=v_k+d-1$ and
$u_k^2=4w_k+(3d-5)v_k+(d-1)^2$; $\mathcal M$ supplies the endpoints.
The term $d^2u_k$ makes the linear coefficient $4(d^2-3b)$ in $\beta_k$
nonnegative. This explains both the four languages and the choice $d^2\ge3b$.

\begin{lemma}\label{lem:decomposition}
With $\alpha_h,\beta_h$ denoting the degree-$d$ homogenizations in
\eqref{eq:certificate},
\begin{equation}\label{eq:mixture}
 \alpha_h=\sum_{\nu\in\{\mathcal M,2,4,6\}}A_\nu P_\nu,\qquad
 \beta_h=\sum_{\nu\in\{\mathcal M,2,4,6\}}B_\nu P_\nu,
\end{equation}
where the positive integer weights are given in Table~\ref{tab:weights}.
\end{lemma}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cll@{}}
\toprule
Language & $A_\nu$ & $B_\nu$\\
\midrule
$\mathcal M$ & $r_1=d^3-2d+1$ & $br_1$\\
$\mathcal L_2$ & $4(d-1)^2+(4d^2-12)(d-1)+2$
 & $4(d-1)^2+4(d^2-3b)(d-1)+2b$\\
$\mathcal L_4$ & $4d^2+12d-32$ & $4d^2+12d-20-12b$\\
$\mathcal L_6$ & $16$ & $16$\\
\bottomrule
\end{tabular}
\caption{Integer mixture weights. A positive weight for an empty language
causes a restart and contributes zero to both polynomials.}\label{tab:weights}
\end{table}
\begin{proof}
Since $r_k=d^3k-2dk^3+k^4$,
\[
 r_{k-1}-2r_k+r_{k+1}=-12u_k+2.
\]
For $1\le k\le d-1$, the coefficients in \eqref{eq:certificate} are
\begin{align}
 \alpha_k&=4u_k^2+(4d^2-12)u_k+2,\label{eq:interiorA}\\
 \beta_k&=4u_k^2+4(d^2-3b)u_k+2b.\label{eq:interiorB}
\end{align}
The endpoint coefficients are instead
$\alpha_0=\alpha_d=r_1$ and $\beta_0=\beta_d=br_1$.
For interior $k$ we have
\[
 u_k=v_k+d-1,\qquad
 4w_k=v_k(v_k-d+3),\qquad
 u_k^2=4w_k+(3d-5)v_k+(d-1)^2.
\]
Substitution in \eqref{eq:interiorA}--\eqref{eq:interiorB} gives every interior
weight in the table. The monochromatic language supplies the endpoints.
All weights are positive because $d\ge4$ and $d^2\ge3b$; in particular,
\[
 B_4=4(d^2-3b)+12d-20>0.
\]
\end{proof}

\section{A single selection gate and charged recognizers}\label{sec:construction}
Let $W=\sum_\nu(A_\nu+B_\nu)$, let $\ellw=\lfloor\log_2 W\rfloor+1$, and put
$C=2^{\ellw}>W$. Each attempt makes a single categorical selection:
\[
 (1,\nu)\text{ with probability }A_\nu/C,\qquad
 (0,\nu)\text{ with probability }B_\nu/C.
\]
The residual probability $1-W/C$ restarts. After selecting $(c,\nu)$, test the
next length-$d$ word for membership in its language. A member produces output
$c$; a nonmember restarts. A rejection may occur before the entire word is
read, without changing any accepted-word probability. Equation~\eqref{eq:mixture}
gives attempt probabilities $\alpha_h/C$ and $\beta_h/C$ for the two outputs.

\begin{samepage}
\begin{lemma}\label{lem:gate}
This categorical choice can be implemented with at most $24\ellw$ transient states
using only the unknown $p$-coin.
\end{lemma}
\begin{proof}
Partition $[0,C)$ into eight consecutive integer intervals with the specified
weights in a fixed order: output $1$ before $0$, and languages
$\mathcal M,2,4,6$ within each output; then add one residual interval. Interpret a prefix of a uniform $\ellw$-bit
integer as a dyadic interval, stopping when it lies wholly in one category.
At each prefix depth an unresolved dyadic interval contains at least one of
the eight thresholds strictly inside. Distinct intervals cannot contain the
same threshold, so at most eight nodes per depth remain unresolved. Integer
thresholds resolve all depth-$\ellw$ singletons. There are at most $8\ellw$ internal
binary decision nodes.

Replace each node by a three-state von Neumann extractor: the first toss
records H or T; the second completes the pair. HH and TT repeat this node,
while HT and TH lead to the two children. Those accepted pairs have equal
probability $p(1-p)>0$, so each node produces a fair decision and terminates
almost surely. It has finite mean cost $1/[p(1-p)]$ input tosses.
The accepted HT or TH edge leaves one of the node's two second-toss
states and leads to the next extractor, a recognizer start, or the common
restart state; no extra leaf or return state is required. The $3\cdot8\ellw$ count includes the initial gate state. All prefix
information is encoded in the state identity.
\end{proof}
\end{samepage}

\begin{samepage}
\begin{lemma}\label{lem:recognizers}
The eight output-specific language tests use at most $28d$ transient states.
\end{lemma}
\begin{proof}
For $\mathcal L_{2j}$, one initial state reads the first letter, rejecting T.
After $i$ consumed letters, $1\le i\le d-1$, the state records $i$ and the
number of runs so far, at most $2j$ possibilities. Run parity determines the
last letter. Exceeding the required run count, or leaving too few letters to
reach it, rejects. Apply these tests on every transition, including out of
the initial state; for $d<6$ the six-run test has its initial state only,
with both edges restarting. The last toss leads directly to the selected output if
the run count is $2j$, and otherwise to restart.
Thus at most $1+2j(d-1)\le2jd$ states suffice. The monochromatic test uses
one initial state and at most two at each subsequent length, hence at most
$2d$. A separate copy encodes each eventual output:
$2(2+2+4+6)d=28d$. No caller address or output bit is stored outside the graph.
\end{proof}
\end{samepage}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Gate decisions use fresh future input after almost-sure stopping times.
Consequently the chosen category has its specified bias-independent
probability and the word test is independent of that selection.
Each return to the common start renews the experiment. Its total terminal
probability
\[
 \eta(p)=\frac{\alpha_h(p,1-p)+\beta_h(p,1-p)}{C}
\]
is positive at every interior $p$, already from the monochromatic contribution.
Repeated attempts therefore terminate almost surely and have success
probability $\alpha_h/(\alpha_h+\beta_h)=f_m(p)$.
For each fixed $p$, the expected total toss count is at most
$[\ellw/(p(1-p))+d]/\eta(p)<\infty$.

It remains to bound $\ellw$. Direct summation of the weights gives
\[
 W=(b+9)d^3+8d^2-(14b+6)d+3b+3.
\]
For $E\ge2$, $d<4\sqrt E$, $b+9\le7E$, and $3b+3\le9E$. Hence
\[
 W<448E^{5/2}+137E
 \le(448+137/4)E^3<512E^3=2^{3m+9}.
\]
Therefore $\ellw\le3m+9$, and Lemmas~\ref{lem:gate}--\ref{lem:recognizers}
give the upper bound in \eqref{eq:bounds}. Since $d=O(\sqrt E)$ and
$m=O(\sqrt E)$, Proposition~\ref{prop:lower} supplies the matching lower order.
All recursions and integer calculations used to construct the graph are
offline; every online operation is one of its deterministic H/T transitions.
\end{proof}

\section{A realization with polynomial mean tosses}\label{sec:fast}
The same positive profiles admit a faster implementation. Instead of testing
a rare length-$d$ word, we select a coefficient position and test a geometric
monomial. Adjacent coupled walks give all these monomials a common denominator.
The coefficient shapes in Table~\ref{tab:weights} are also the masses of
medians of small uniform subsets, which can be sampled with only linearly
many states. The precise state improvement is over the direct-gate baseline below;
polynomial mean time does not by itself require the median selector.

\paragraph{The direct-gate baseline.}
Lemma~\ref{lem:adjacent} and one categorical gate over all $2(d+1)$ positions
$(c,k)$ already give an exact polynomial-time factory: use weights
$\alpha_k,\beta_k$ and then run $e_k$. With
$\ellf=\lceil\log_2(d-1)\rceil$, the same gate and acceptance estimates used
below give at most
\[
 3(2d+2)(5\ellf+7)+6d-2=O(d\log d)
\]
states and mean at most
\[
 \frac52d^2\left(d^2+\frac{2(5\ellf+7)}{p(1-p)}\right).
\]
Theorem~\ref{thm:fast} removes a factor of order $\log d=\Theta(m)$ from
this direct state upper bound, while retaining the same polynomial time
orders. This is an asymptotic state improvement, not a claim of practical
superiority: for every $m=4,\ldots,10$ in the finite comparison, the direct
gate uses fewer states than the median compiler. At $m=8$, for example,
the counts are $5257$ versus $9661$, with fair means about $11145.8$ and
$12895.5$. The support gives the exact comparison and its scope.

\subsection{Geometric events from adjacent walks}
Write $q=1-p$, $z=p/q$ and $G_N(z)=\sum_{k=0}^{N-1}z^k$.
An H-right/T-left walk on $\{0,\ldots,N\}$ started at $i$ exits at $N$ with
probability
\[
 h_i(z)=\frac{\sum_{k=N-i}^{N-1}z^k}{G_N(z)}.
\]
This solves the harmonic recurrence, with $h_i(1)=i/N$ by continuity.

\begin{lemma}\label{lem:adjacent}
For $N\ge2$ and $0\le k\le N-1$, the event
$e_k(p)=z^k/G_N(z)$ is realized by a common $3N-4$-state H/T graph with
entry depending on $k$. Its mean cost is at most $(N-1)^2$ tosses, uniformly
over entries and $0<p<1$.
\end{lemma}
\begin{proof}
Start walks at $i-1,i$, where $i=N-k$, and drive them by the same toss until
one absorbs. Their order and distance one are preserved while both are
active. Continue the remaining walk on subsequent tosses. The final absorber
pairs are $00,01,11$, so the probability of different absorbers is
$h_i-h_{i-1}=e_k$. No independence between the walks is required.

Only one position is stored before the first absorption. There are $N-2$
pair states and two families of $N-1$ single-walk states. At $i=1,N$ one
walk is already absorbed, so enter the single-walk family directly. For
$N=d+1$, Table~\ref{tab:coupling} specifies every boundary and entry.
The start index is an entry address, not an additional retained datum.
Success and failure have fixed continuations.

For the cost, a walk on $\{0,\ldots,\ellwalk\}$ has mean exit time at most
$\ellwalk(\ellwalk-1)/2$ from any start and any interior bias. For $p>1/2$, put
$x=2p-1$ and $\rho=q/p$. The probability of absorption before the next
return from an interior site $j$ is
\[
 p\frac{1-\rho}{1-\rho^{\ellwalk-j}}+
 q\frac{\rho^{j-1}(1-\rho)}{1-\rho^j}
 =\frac{x(1-\rho^{\ellwalk})}{(1-\rho^j)(1-\rho^{\ellwalk-j})}.
\]
Thus the expected number of visits to $j$ from $j$, including its initial
visit, is the reciprocal. AM--GM on $\rho^j+\rho^{\ellwalk-j}$ gives
$(1-\rho^j)(1-\rho^{\ellwalk-j})\le(1-\rho^{\ellwalk/2})^2$.
After division by $1-\rho^{\ellwalk}$, the resulting factor is
$\tanh((\ellwalk/2)\operatorname{atanh}x)$. Concavity of $\tanh$ then gives
\[
 \frac{(1-\rho^j)(1-\rho^{\ellwalk-j})}{x(1-\rho^{\ellwalk})}
 \le\frac{\tanh((\ellwalk/2)\operatorname{atanh}x)}x\le\frac{\ellwalk}{2}.
\]
At fairness the limit is $2j(\ellwalk-j)/\ellwalk\le \ellwalk/2$; reflection covers $p<1/2$.
Starting elsewhere multiplies by a hitting probability at most one.
Summing visits over $\ellwalk-1$ interior sites proves the bound; $\ellwalk=1$ is trivial.
In the pair phase the lower walker moves on $\{0,\ldots,N-1\}$,
followed by a single-walk phase
of length $N$, so their bounds sum to $(N-1)^2$. Both absorb almost surely.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.20\linewidth}p{.30\linewidth}p{.40\linewidth}@{}}
\toprule
States & Meaning & H/T transitions\\
\midrule
$P_j$, $1\le j<d$ & Pair $(j,j+1)$ active & Shift $j$ up/down; H from $P_{d-1}$ goes to $U_d$, T from $P_1$ to $L_1$.\\
$L_j$, $1\le j\le d$ & Lower at $0$; upper at $j$. & Shift $j$ up/down; H exit at $d+1$ succeeds, T exit at $0$ fails.\\
$U_j$, $1\le j\le d$ & Upper at $d+1$; lower at $j$. & Shift $j$ up/down; H exit at $d+1$ fails, T exit at $0$ succeeds.\\
\bottomrule
\end{tabular}
\caption{One output-specific event graph. Entries are $e_0:U_d$,
$e_d:L_1$, and $e_k:P_{d-k}$ for $1\le k<d$. Failure restarts the whole
attempt; success emits the selected output.}\label{tab:coupling}
\end{table}

\subsection{Coefficient selection through subset medians}
\begin{lemma}\label{lem:median}
For integers $1\le j\le r\le\min(5,n)$, the $j$th member of a uniform
$r$-subset of $n$ ordered points can be sampled by an H/T automaton.
All such selectors on one balanced interval tree, including two eventual
output flags, need at most $10800n$ transient states in total.
\end{lemma}
\begin{proof}
Split an interval into left length $\lambda=\lfloor n/2\rfloor$ and right
length $n-\lambda$. The left subset size $t$ has integer weights
\[
 \binom{\lambda}{t}\binom{n-\lambda}{r-t},\qquad
 \max(0,r-n+\lambda)\le t\le\min(r,\lambda),
\]
totaling $\binom{n}{r}$. Median gates list $t$ increasingly. If $j\le t$, continue left with $(t,j)$; otherwise
continue right with $(r-t,j-t)$. Conditional subsets in the chosen child
are uniform. Induction proves the law, without sampling discarded contents.
Singletons and deterministic choices are resolved offline.

A categorical gate with $K$ nonzero integer weights totaling $V$ needs at
most $3K\lceil\log_2 V\rceil$ states: use dyadic intervals for a uniform
integer below $2^{\lceil\log_2 V\rceil}$, reject the excess, and stop on a
cell contained in one category. There are at most $K$ unresolved cells per
depth, each represented by a private three-state fair-bit extractor as in
Lemma~\ref{lem:gate}. Rejection returns to this gate's fixed root. The
online integer and prefix are graph addresses, not free registers.

At interval length $\ell$ there are at most six weights and denominator
$\binom\ell r\le\ell^5$, hence at most $90\lceil\log_2\ell\rceil$
states per context. There are at most $15$ pairs $(r,j)$ with $r\le5$,
and two output flags. All inherited interval endpoints, rank and flag are
encoded in this context; no caller or stack survives.
For the balanced tree,
\[
 \sum_{I\text{ internal}}\lceil\log_2|I|\rceil\le4n.
\]
Indeed, nodes with $2^{\kappa-1}<|I|\le2^\kappa$ form an antichain: even for an odd
length, a child has at most $2^{\kappa-1}$ points. Their intervals are disjoint,
so there are at most $n/2^{\kappa-1}$ of them. Sum
$n\sum_{\kappa\ge1}\kappa/2^{\kappa-1}=4n$. The state total is therefore
$30\cdot90\cdot4n=10800n$.
\end{proof}

For subset sizes $1,3,5$ in $\{1,\ldots,d-1\}$, the median masses at $k$
are respectively proportional to $1,v_k,w_k$ from~\eqref{eq:basis}; their
normalizers are $\binom{d-1}1,\binom{d-1}3,\binom{d-1}5$.
This follows by choosing equally many points on either side of $k$.
These are precisely the interior shapes of our positive profiles.

\subsection{Complete factory and resource bounds}\label{subsec:fastproof}
\begin{proof}[Proof of Theorem~\ref{thm:fast}]
Put $V=\sum_{k=0}^d(\alpha_k+\beta_k)=8R(1)$ and $N=d+1$.
Select $(c,k)$ with probability $\alpha_k/V$ for $c=1$ or $\beta_k/V$
for $c=0$. Fix output $1$ before $0$; within each output, list endpoints
$0,d$ and then subset sizes $1,3,5$. Median gates list $t$ increasingly.
The fair-bit convention is HT for the lower dyadic half and TH for the upper.
These orders specify the compiler examples; they do not affect the target law.
First select among at most ten classes: the two
endpoints have weights $A_{\mathcal M}$ each for output $1$, or
$B_{\mathcal M}$ each for output $0$; an interior size-$2j-1$ class has
weight $A_{2j}\binom{d-1}{2j-1}$ or $B_{2j}\binom{d-1}{2j-1}$,
$j=1,2,3$. Here $A_6=B_6=16$; omit empty subset classes. In an interior
class sample its median by Lemma~\ref{lem:median}. Class mass times median
mass gives the specified coefficient law exactly.

Run $e_k$ in the copy corresponding to the selected output. On success emit
that output; otherwise restart selection. Only the output flag persists,
in two event copies. Fresh input after each selection stopping time yields
one-attempt terminal probabilities
\[
 \frac{\alpha(z)}{VG_N(z)},\qquad \frac{\beta(z)}{VG_N(z)}.
\]
The common denominator and restart give the target ratio~\eqref{eq:ratio}.

Let $\ellf=\lceil\log_2(d-1)\rceil\ge2$. The two event graphs use $6d-2$
states; all median contexts use at most $10800(d-1)$. Since
\[
 r_k\le\frac5{16}d^4,\quad
 V\le\frac52(d-1)d^4\le\frac52d^5<2^{5\ellf+7},
\]
the root gate uses at most $30(5\ellf+7)$ states. Their sum is
$10806d+150\ellf-10592<12000d$, using $\ellf\le d$. This counts every extractor,
prefix, interval, rank, output flag and continuation; no online arithmetic
or unrepresented return address is used.

For acceptance, $u_k\ge d-1$ at interior positions implies $r_k\ge r_1$.
Convolution gives $\alpha_k\ge r_1$ for all $k$, including endpoints, and
$\beta_k>0$. Since $r_1=(d-1)(d^2+d-1)\ge(d-1)d^2$,
\[
 \sigma(p)=\sum_{k=0}^d\frac{\alpha_k+\beta_k}{V}
                \frac{z^k}{G_N(z)}\ge\frac2{5d^2}.
\]
At fairness $e_k=1/(d+1)$, so $\sigma(1/2)=1/(d+1)$ exactly.

A rejection gate needs at most twice its bit length in expected fair bits.
The root needs at most $2(5\ellf+7)$; there are at most $\ellf$ median levels, each
needing at most $10\ellf$. Thus selection uses at most $40\ellf^2$ expected fair
bits, each costing $1/(pq)$ original tosses. Conditional expectation at
each requested bit justifies this cost also for an adaptive number of bits.
Lemma~\ref{lem:adjacent} adds at most $d^2$ tosses per attempt.
If $\tau$ denotes its duration, the renewal mean is $\E\tau/\sigma(p)$: the expected
costs of reached attempts form a geometric series. This establishes
finiteness without assuming independence between duration and success.
Consequently
\begin{equation}\label{eq:fastall}
 \E_p T\le\frac52d^2\left(d^2+\frac{40\ellf^2}{p(1-p)}\right)
 \qquad(0<p<1).
\end{equation}
On $[1/4,3/4]$ this is at most $(3215/6)d^4<600d^4$.
At fairness it is at most
$(d+1)(d^2+160\ellf^2)\le161(d+1)d^2<200(d+1)d^2$.
Finite mean implies almost-sure halting throughout the open bias domain.
\end{proof}

\section{Examples and finite verification}\label{sec:examples}
At $m=1$, $E=2$, $b=5$ and $d=4$, the weight vectors are
\[
 A=(57,194,80,16),\qquad B=(285,58,32,16).
\]
The six-run language is empty. The success and failure coefficient arrays are
$(57,194,274,194,57)$ and $(285,58,90,58,285)$, respectively.
For example, at head count $2$ the four-run count is one, so the middle
coefficients are $194+80=274$ and $58+32=90$.
Here $W=738$, $\ellw=10$ and $C=1024$; an empty-language selection restarts.

The literal compiler gives Table~\ref{tab:examples}. These examples are not
state-minimal. For each graph the support supplies a rational-polynomial
potential at every state over the common positive denominator
$2[1+2^m(2p-1)^2]$. Exact checking of all harmonic equations, the output
values and the start value, together with a path from every transient state
to an output, establishes its response for every interior $p$ by uniqueness
of the finite absorbing-chain equations. A separately implemented graph-only
solver also checks seven rational biases per example, ignoring those
potentials. These checks supplement the universal proof; they do not
extrapolate it from finitely many $m$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$ & $d$ & $\ellw$ & Transient states & Bound in \eqref{eq:bounds}\\
\midrule
1&4&10&186&400\\
2&6&12&276&528\\
3&8&14&335&656\\
4&10&16&418&784\\
5&14&18&539&968\\
6&20&21&755&1208\\
\bottomrule
\end{tabular}
\caption{Literal single-gate realizations; all control and fair-extraction
states are included.}\label{tab:examples}
\end{table}

For the fast realization at $m=1$, the root class weights, ordered as the
two endpoints followed by subset sizes one and three, are
$(57,57,582,80)$ for output $1$ and $(285,285,174,32)$ for output $0$.
They total $1552=8R(1)$. The literal fast compiler has $196$ transient states;
at fairness its exact mean is $34505/194$, about $177.86$ tosses.
At $m=8$ it has $9661$ states and fair mean
$1609530347/124813$, about $12895.53$, compared with approximately
$3.4\cdot10^{12}$ for the word realization at that parameter.
These are fixed compiler examples, not an asymptotic time estimate or
optimized state counts.

The support checks the fast graph's exact probability and mean at 27
rational $(m,p)$ pairs ($m=1,\ldots,5,10$), with three additional retained
$m=8$ cases. The event law is checked at 162 small entries, and the median
and split counts at 221 and 114 cases. A reviewer-derived whole-chain solver
and independently written $m=1$ compiler provide complementary checks.
They corroborate the implementation; the general argument in
Section~\ref{sec:fast} proves the parameter-uniform conclusion.
No all-$p$ certificate is supplied for the fast graphs; their correctness
for all interior biases, at each fixed $m$, rests on Section~\ref{sec:fast}.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The parameter is a positive integer fixed at compilation, and the unknown
bias ranges over $(0,1)$. The result determines an asymptotic state order,
not exact minima or a best leading constant. The fixed number of word
languages is essential to the additive cost; no such bound for arbitrary
positive coefficient arrays is asserted. Theorem~\ref{thm:fast} gives polynomial mean tosses in $E=2^m$ with
the same state order. Optimal toss complexity and sharper joint constants
remain open here. For the word construction alone the mean cost is
doubly exponential in $m$ at $p=1/2$. To see this, write $T_m$ for
the total toss count. Direct summation gives
\[
 R(1)=\sum_{k=1}^{d-1}r_k
 =\frac{d(d^2-1)(6d^2+1)}{30}\sim\frac{d^5}{5},\qquad
 \eta(1/2)=\frac{8R(1)}{2^dC}.
\]
Since $b\sim d^2/3$, the displayed formula for $W$ gives $W\sim d^5/3$;
also $W<C\le2W$. The mean number of attempts is therefore
$1/\eta(1/2)=\Theta(2^d)$. Each attempt uses at least one toss and has mean
at most $4\ellw+d$, so renewal gives
\begin{equation}\label{eq:time}
 \mathbb E_{1/2}T_m=2^{d+O(\log d)}
 =2^{(\sqrt6+o(1))2^{m/2}}.
\end{equation}
This describes our realization, not the least expected time among factories
for $f_m$.

\paragraph{Research standard, status and verification.}
Under AIM-R v2.6 Accepted~\cite{aimr}, the principal results remain candidate
theorems. The general proof uses the classical tree and sector arguments and
the explicit language realization, adjacent coupling and subset-median
compilation. Finite graphs are checked with exact
rational arithmetic and independent implementations, but this does not
mechanically verify the universal constructions. No proof assistant or
qualified-human verification route covers all load-bearing arguments.

\paragraph{AI assistance and actual human assessment.}
GPT systems assisted with the mathematics, programming, literature assessment
and exposition. ChatGPT (OpenAI) reviewed proof components, and Claude
(Anthropic) provided final-cycle adversarial review of the complete Version~2
article and support, including a fresh-context exposition audit; the report
records the reviewed edition, findings and affected-edition checks.
Robert Barritz selected the target and scope, commissioned checks and reviews,
and retains release and correction responsibility. No human mathematical
proof examination is documented, and no formal proof assistant was used.

\paragraph{Tools and computational resources.}
The Tool and Computational Resource Disclosure is as follows: the certificates,
compiler and checkers use Python's standard library and exact integers and
rational polynomials; the fast graph solver uses Python's exact rational
numbers. Decisive replay needs no solver, accelerator, network
connection or external AI service. The report separates finite checks,
general proof review and document-production tools.

\paragraph{Reproducibility and supporting material.}
The companion archive \suppfile\ contains the article source, the
\emph{Verification and Reproducibility Report}, Version~2
(\nolinkurl{Verification_report_v2.pdf}), and \nolinkurl{README_FIRST.txt}.
The README distinguishes integrity checks, illustrative coefficient tests and
full finite replay; \texttt{python -B verify.py} regenerates the word examples
and the two retained fast witnesses
and performs both constructions' advertised exact checks. These filenames identify the
accompanying versioned materials without relying on a private machine path.

\paragraph{Reuse and declarations.}
Original article text, code and data are offered under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal},
to the extent the author can waive rights. Cited works retain their own rights;
no third-party source paper is redistributed.

\paragraph{Corrections.}
Reports should identify the edition and affected statement and use
\url{https://tally.so/r/XxVr7O}. Robert Barritz is responsible for preserving
released editions and linking substantive corrections under the AIM-R process.

\end{document}